\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.12in,headheight=15pt]{geometry}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\definecolor{ink}{RGB}{22,62,87}
\usepackage[colorlinks,allcolors=ink,pdftitle={The Zarankiewicz number z(33;2)},pdfauthor={Yao Liu}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\code}[1]{\texttt{#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{ink}\LARGE\bfseries The Zarankiewicz number \(z(33;2)\)\par}
\vspace{7pt}
{\large A computer-assisted proof using geometrically constrained tree search\par}
\vspace{13pt}
Yao Liu\\[3pt]
{\small 15 December 2026}
\end{center}
\begin{abstract}
We give a computer-assisted argument for \(z(33;2)=195\). A known construction attains this many ones in a \(33\times33\) binary matrix with no all-one \(2\times2\) submatrix. For the upper bound we use the Afzaly--McKay bound on the number of edges in a graph of girth at least six on \(64\) vertices. Geometrically constrained tree search (GCTS) enforces consistency between low-degree neighborhoods on the two sides of the incidence graph, leaving thirteen unordered pairs of degree sequences. Two selected rows define a grid on which other columns act as partial permutations. Bounds for these permutations force enough intersections to yield, in two central cases, incompatible factorizations of \(K_6\) and an obstruction to factoring a prescribed Gram matrix. We include Python programs for the finite checks.
\end{abstract}

\section*{Introduction}
Write \(z(n;2)\) for the maximum number of ones in an \(n\times n\) binary matrix with no rectangle of ones. Equivalently, it is the largest number of edges in a \(C_4\)-free bipartite graph with two parts of size \(n\). A useful reference point is the incidence matrix of the projective plane over \(\mathbb F_5\). It has \(31\) rows and columns, six ones on each line, and exactly one common entry for every pair of rows. As \(31\binom62=\binom{31}2\), convexity shows that its \(186\) ones are optimal. For the relation between finite geometries and nearby Zarankiewicz numbers, see Dam\'asdi, H\'eger and Sz\H onyi~\cite{dhs}.

Two orders later, the same pair count gives only \(z(33;2)\le203\). Indeed, among row sums totaling \(204\), convexity gives at least
\(27\binom62+6\binom72=531>\binom{33}2\) pairs.
The Leaps in Bounds entry~\cite{lib} records a Lean upper bound of \(202\) credited to \code{pinetail-a} and a construction of weight \(195\) credited to \code{daniel-munro}. We address the gap between these values.

\begin{theorem}\label{main}
Assuming the tabulated extremal bound in Section~1, \(z(33;2)=195\).
\end{theorem}

The construction appears in Appendix~A. For the upper bound, consider a matrix with exactly \(196\) ones. Deleting ones preserves the forbidden-rectangle condition, so this suffices. Relative to degree six, either side has total deficit only two. The difficulty is that a degree surplus at one vertex may hide a much larger deficit elsewhere. We first control where these surpluses can occur. We then use pairs of rows to determine which other rows must meet. Finally we exploit the structure of the few pairs allowed to miss.

\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Necessary conditions imposed successively & Profile pairs remaining\\
\midrule
Degree sums, pair counts and moment inequalities (Section~1) & \(269\)\\
Low neighborhoods, tight pairs and reachability (Sections~2--3) & \(30\)\\
Joint consistency by GCTS (Section~3) & \(13\)\\
No high vertices, then one per side (Sections~4--5) & \(5\)\\
Several high vertices (Section~6) & \(0\)\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Conventions.}
Rows and columns are vertices and a one is an edge. Two distinct vertices on the same side \emph{meet} if they have a common neighbor, necessarily unique. Otherwise they \emph{miss} each other. We use the term incident for vertices on opposite sides. Every argument may be transposed. A profile is a multiset of degrees on one side. Pairs of profiles are taken up to transposition.
\section{Reducing the degree sequences}

\textbf{External input.} The Afzaly--McKay table of extremal graphs~\cite{am}, section for girth at least six, lists \(189\) edges as the maximum on \(64\) vertices. Its qualification \(\ge31\) concerns the number of graphs. The incidence graph is bipartite and has no \(4\)-cycle, so any induced subgraph has girth at least six, counting a forest as having infinite girth. This input covers deleting two vertices on the same side as well as on opposite sides. We do not replicate that computation.

Deleting any two vertices costs at least seven edges. Hence their degrees sum to at least seven, or eight if adjacent. Both sides have mean less than six. Every degree is therefore at least two, with at most one vertex below four. Each vertex \(u\) satisfies
\[
 \sum_{w\sim u}(d(w)-1)\le32. \tag{1}
\]
Indeed, the terms count distinct other vertices reached in two steps. A vertex of degree at least twelve would contribute at least \(11\cdot3+1=34\) on the left, since at most one neighbor has degree below four. Thus no degree exceeds eleven. Call degrees below six low, six ordinary and above six high. At most \(22\) vertices on a side are high, since \(196\ge 7h+4(33-h)-2\) for \(h\) high vertices.

Write \(y_i=d_i-6\) for the column deviations. Then \(\sum y_i=-2\) and \(V=\sum y_i^2\le88\) by \(\sum d_i(d_i-1)\le33\cdot32\). For any \(h\) selected rows with \(t\) entries in total, let \(x_i\) count their entries in column \(i\). We have
\[
 \sum x_i^2\le h(h-1)+t,\qquad \sum x_i y_i\le32h-5t.
\]
The first inequality counts shared pairs and the second sums (1).

The first enumeration, \code{d196.py}, lists sorted high deviations and fills the remaining degrees by the total deficit, using the minimum and pair bounds above. It applies these necessary tests on both sides.

\begin{itemize}
\item For all high rows together, sum \((x_i-j)(x_i-j-1)\ge0\) with \(j=2,3\), using \(t\ge7h\).
\item For the rows of degree at least each threshold from seven through eleven, apply the same inequality to \(x_i+y_i\), for \(0\le j\le3\). This gives
\[
 V\ge2(5t-32h)+(2j+1)(t-2)-33j(j+1)-h(h-1)-t.
\]
\item For the \(h\) highest rows, all high, the deficit \(5t-32h\) must not exceed the total available low column deficit plus \(\binom h2\) times the largest deficit. Each additional use of a column beyond the first can be charged to a different pair of those rows.

\end{itemize}

\paragraph{Enumeration.} For each allowed high count enumerate weakly increasing lists of positive deviations in \(\{1,\dots,5\}\). The total negative deviation in absolute value must equal their sum plus two. Choose the exceptional degree below four, if present, then the number of fours. This determines the number of fives and hence of sixes. Discard negative multiplicities and apply the pair and variance bounds before pairing profiles.

These tests leave \(269\) unordered pairs of profiles with degrees at most eight. For each profile enumerate the subsets of low neighbors of each high vertex. Each subset must give nonnegative slack
\[
 s(u)=\sum_{\substack{w\sim u\\d(w)<6}}(6-d(w))-(5d(u)-32).
\]
By (1) this is exactly the number of misses plus the sum of excesses of high neighbors. A \textbf{tight} vertex has slack zero, so meets every other vertex on its own side and has no high neighbors. We enforce the low degree capacities and pairwise intersections of size at most one. Equal-degree high vertices can be ordered by subset index, allowing repetitions. This already excludes every profile pair involving an eight. The rest of the argument uses \(d\le7\).

\section{Partial permutations on a six-by-six grid}

For two chosen rows, use their nonshared column sets as the axes of a grid whenever these sets have size six each. Any other row hitting both sets determines one cell, since it hits each set at most once. No two rows determine the same cell. A column outside the union selects a matching of cells, meaning at most one in any grid row or grid column. Two outside columns select matchings with at most one common cell.

Here and below an outside column excludes the shared column as well as both axes. If there are \(p\) outside columns, \(F\) full matchings, \(S\) of size five and total matching size \(T\), then
\[
 T\le 5p+F,\qquad T\le4p+2F+S. \tag{2}
\]
These two inequalities explain all thresholds used below.

A grid with filled cells thus has a complementary set of \emph{holes}. The following checks are all finite tests in \code{grids.py} and \code{holes.py}. Let \(F\) be the number of size-six matchings among the outside columns. A collection in a test always has pairwise intersections of size at most one. A load is the number of selected matchings using a cell.

\begin{itemize}
\item \textbf{M1.} For hole counts \((1,1,1,1,1,1)\) on both axes, or on one axis with \((0,1,1,1,1,2)\) on the other, there is no collection of thirteen full matchings.
\item \textbf{M2.} For hole counts \((1,1,1,1,1,2)\) on both axes, there are no twelve full matchings. For \(F=9,10,11\) there is no collection of \(F\) full and \(30-2F\) size-five matchings with loads at most five and at most one load of five. For \(F=10,11\), even allowing any number of loads of five gives none.
\item \textbf{M3.} Use either \(A=(1,1,1,1,2,2)\) on both axes or \(B=(1,1,1,1,1,3)\) on both. There are no eleven full matchings. For \(B\), \(F=8,9,10\), there are no \(F\) full and \(20-F\) size-five matchings with loads at most five and at most one load of five. For \(A\), \(F=9,10\), there are no \(F\) full and \(29-2F\) size-five matchings with loads at most five and at most two loads of five. A further test using \(18-F\) size-five matchings for \(A\) is described in Section 6.

\end{itemize}

For clarity, these counts refer to subcollections. If more size-five matchings are present one may discard extras. The code enumerates all arrangements of holes with the prescribed margins. Rows of equal hole count are sorted by their sets of holes. Permuting columns of equal hole count and re-sorting rows gives a canonical representative. For M1 there is one board per margin pair, for M2 there are two, and for M3 there are seven of type \(A\) and two of type \(B\).

The Python checker enumerates all permutations on six letters. It keeps full matchings avoiding the holes and, separately, deletes each possible entry from every permutation before testing for holes. This lists each matching of size five exactly once, since its missing row and column determine a unique completion on the unpunctured board. It lists compatible full matchings in increasing order, intersecting the remaining candidate sets at every step. While selecting the \(F\) full matchings, it intersects the lists of compatible size-five matchings, then enumerates compatible subsets of the required size in increasing order. It prunes by remaining cardinality and monotonicity of cell loads. No heuristic cutoff is used. The printed columns are the hole mask, the numbers of full and size-five matchings requested, the cap on cells reaching load five, the full collections counted, and the number passing the extension test. With no extension requested only the full-matching count is tested.

\subsection{Tight pairs}

\begin{lemma}\label{tight}
Two tight high rows cannot share a low column of degree at most four.
\end{lemma}
\begin{proof}
Each sees total low deficit exactly three. A column of degree two alone would exceed three. If their common column has degree \(c=3\) or \(4\), the two sets of six other neighbors define the grid. The \(c-2\) other rows at the common column are called special. Every remaining row meets both chosen rows, hence gives a grid cell. There are \(20\) outside columns.

For \(c=3\) there are \(30\) cells, with M1 margins because the six other neighbors are ordinary. Each cell row uses two entries inside the axes, leaving its degree minus two for the outside matchings. Their total size is at least \(4\cdot30-4-1=115\), since the two chosen rows account for two units of excess and the special row has degree at most seven. Thus \(F\ge15\), impossible by M1.

For \(c=4\) there are \(29\) cells. On each axis exactly one of the six columns has degree five, the others six, giving M2. Total size is at least \(4\cdot29-4-2=110\), so \(F\ge10\). If \(F=10\) or \(11\), at least \(30-2F\) matchings have size five, since the others have size at most four. M2 gives the contradiction. \end{proof}

\section{GCTS on low neighborhoods}

Each low vertex must choose its neighbors on the opposite low side. A choice is useful only if it permits sufficiently many meetings with high vertices on its own side. The same entry also affects meetings on the other side. This coupling is what we search.

\subsection{How many high rows can a low row reach?}
The second enumeration, \code{reduce.py}, now forbids the preceding tight pairs. For any assignment of low neighbors to the high rows, compute \(m\), the largest number of those subsets that are pairwise disjoint, and \(m_0\), the analogous maximum restricted to tight high rows. An ordinary column can be incident with at most \(m\) high rows and at most \(m_0\) tight high rows. Otherwise two of them would already share a low neighbor. For each low column retain its degree, numbers of tight and total high neighbors, and sum of their slacks. Record the transpose information too.

Suppose a low row of degree \(d\) already has \(r\) high neighbors whose slacks sum to \(a\). It has \(d-r\) slots left. For a first upper estimate give every slot capacity \(m\) and add the largest positive gains available from using distinct low columns instead. Exclude full columns and those forbidden by the degree sum bound. Make the same estimate using only tight high rows. All tight high rows must be reached, since none can use a high column. For all high rows, the high columns contribute at most \(a\) additional hits. The remaining shortfalls, summed over low rows, cannot exceed the total slack of high rows. Apply both ways. This leaves \(30\) profile pairs.

\subsection{Points, placements and exclusions}
The GCTS search in \code{mutual.py} uses a fixed point at step zero for each low row and column. A placement chooses its entire subset of opposite low vertices. For each choice the number of high rows reached via these low columns is exactly the sum of their high counts, as repeated hits are forbidden. Each remaining ordinary slot contributes at most \(m\). Again enforce the tight and total bounds. Low-to-low entries must agree in both directions. Two low rows cannot share two low columns. If they share one, their high neighborhoods must be disjoint, so their high counts cannot sum to more than the number of high columns.

More explicitly, let \(h,h_0\) count high and tight high rows. For a low row with chosen low columns \(J\), let \(q,q_0\) count the corresponding high and tight hits through \(J\). Put \(u=d-r-|J|\). We require
\[
 u\ge0,\quad q\le h,\quad q_0\le h_0\le q_0+um_0,\qquad
 \delta=\max(0,h-q-um).
\]
If \(S_H\) is the sum of high row slacks, we require
\(\sum_{\rm low\ rows}\max(0,\delta-a)\le S_H\).
Indeed, each unit still unaccounted for is a distinct missed pair consisting of a low and a high row.

There is one further necessary budget. A high-to-high edge spends one slack unit on each side. In a high column with \(b\) low neighbors this edge can reach \(b\) low rows, gaining at most \(b-1\) over spending a unit on a miss. List \(b-1\) once per unit of column slack for every high column. If the resulting list in descending order is \(g_1,\ldots,g_k\), then
\[
 \sum_{\rm low\ rows}\delta\le S_H+\sum_{i=1}^{\min(k,S_H)}g_i.
\]
Indeed at most \(S_H\) such edges can occur, and no column can supply more such edges than its slack. Impose the transpose budget as well.

\subsection{Completeness of branching}
Each placement gives value one to its own point and zero to every other point. All points have the same introduction time, and distinct points have disjoint positive supports. Thus both age and adjacency preferences tie. The shared point selector tests empty and forced domains globally, then chooses one point and keeps its full list of alternatives. Each move covers only its own point. Compatibility and budget checks remove choices at other points. Domain copies restore the state on rollback. Only exhaustive failure excludes a profile. Here the ordering uses a fixed random seed and does not affect the exclusion.

In particular, fix any putative matrix realizing the current assignments. Its low subsets survive the necessary inequalities. Whichever point is selected next, one of the siblings is its actual subset in the matrix. Induction on the unassigned points proves that the search cannot lose that matrix. Conversely a successful branch need only satisfy the recorded constraints. The summaries discard information about the names of individual high neighbors.

\subsection{A forced choice that fails on the opposite side}
Consider the profile \((4,5^5,7^5)\) on both sides, with exponents indicating multiplicity and all unlisted degrees equal to six. The preliminary tests in \code{reduce.py} leave one pair of summaries for this profile. On either side \(m=m_0=1\), and the low vertices have the following counts.
\begin{center}
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
Multiplicity & Degree & High neighbors & Tight high neighbors\\
\midrule
\(1\)&\(4\)&\(3\)&\(1\)\\
\(4\)&\(5\)&\(2\)&\(1\)\\
\(1\)&\(5\)&\(3\)&\(3\)\\
\bottomrule
\end{tabular}
\end{center}
There are three tight high rows. The degree-four row has just one slot left through which to reach all three. It must therefore use the last column type in the table. Now read this entry from the column side. That column has two slots beyond its three high neighbors, and the forced entry reaches just one tight high column. Its last slot must reach at least two more. Only the last row type could do this, but using that row would reach \(3+3=6\) high columns through two rows when there are only five. A repeated meeting is forbidden. The two local choices are inconsistent.

\subsection{Output of the reduction}
\begin{proposition}\label{profiles}
Every counterexample of weight \(196\) has one of the following profile pairs, up to transposition.
\end{proposition}
Write a profile by listing all degrees other than six in increasing order. For example, \((5,5)\) means two degree-five vertices and thirty-one ordinary vertices. The checker asserts exactly the following thirteen unordered pairs survive.

\begin{enumerate}
\item Both profiles drawn from \(\{(5,5),(4)\}\), giving three pairs.
\item Both drawn from \(\{(5,5,5,7),(4,5,7),(3,7)\}\), excluding \((3,7)\) on both sides by the degree sum bound, giving five pairs.
\item The same profile on both sides, drawn from
\[
 (5^6,7^4),\quad(4^2,5,7^3),\quad(5^7,7^5),\quad
 (4^2,5^3,7^5),\quad(4^4,7^6).
\]
Here exponents denote multiplicities.

\end{enumerate}

\clearpage
\section{Ordinary rows and a factorization obstruction}

For the first two families there is at most one high vertex on either side. If present it is tight, because the entire low deficit on the opposite side is three. Call an ordinary row \textbf{clean} if its six columns are ordinary.

\begin{lemma}\label{clean}
If each side has at most one high vertex and every such vertex is tight, a clean row meets every other ordinary row that avoids low columns.
\end{lemma}
\begin{proof}

Suppose not. Use these two disjoint rows as axes. The clean row meets exactly \(30\) of the other \(31\) rows besides the axes. The other chosen row meets \(30\) or \(31\), according as it uses zero or one high column. Thus \(m=29\) or \(30\) grid cells occur. There are \(21\) outside columns. The \(31-m\) nongrid rows besides the axes are not high, since a high row meets both axes. The sum of the sizes of the outside matchings is at least \(4m-2\), since each cell row contributes its degree minus two and the omitted rows have no positive excess.

If \(m=30\), the holes have M1 margins. Indeed, on an all-ordinary axis each group has five available rows. If an axis contains the high column it has one group of six, the others of five, and one row on that axis lies outside the grid. The opposite axis then has six groups of five. The total size is at least \(118\), requiring \(F\ge13\), impossible.

If \(m=29\), both axes are clean with one nongrid row on each. Thus M2 applies. The total size is at least \(114\), so \(F\ge9\) and at least \(30-2F\) matchings have size five. Only a high row can have load five. M2 again rules this out. The lemma holds for columns as well.
\end{proof}

\subsection{No high vertices}

If a column has degree four, it is the only short column. At least \(27\) rows are clean. Each misses exactly two other rows, so at least \(54\) pairs must be missed since these clean rows meet each other. But the total number of missed pairs is
\[
 \binom{33}2-32\binom62-\binom42=42.
\]
This also works after transposition.

It remains to handle two short vertices of degree five on each side. Call them \(S\). Ordinary vertices touching \(S\) on the opposite side are of type \(B\). Clean vertices are of type \(G\). On each side there are at least \(21\) vertices of type \(G\), and exactly \(43\) missed pairs in total, by the same count with two short columns. As every \(G\) misses two others but no other \(G\), there are exactly \(21\) vertices of type \(G\). Consequently the ten neighbors of the two opposite \(S\) vertices are distinct and ordinary. Thus the two \(S\) vertices miss each other and this is the sole missed pair among vertices of types \(S,B\).

Take a \(B\) row \(b\). It touches one short column \(s\), and meets all five rows on the other short column \(t\), since they are of type \(B\). This requires five different columns on \(b\), none of them \(s\), so every ordinary column on \(b\) meets \(t\). It meets \(s\) as well, via \(b\). Hence an ordinary column missed by either short column contains no \(B\) row. It is itself of type \(G\), by the sole missed pair observation, so it contains only \(G\) rows and misses both short columns.

A short column misses seven columns in total, including the other short column. This gives a common set of six ordinary columns missed by both. Call them free columns. They contain only \(G\) rows. Any two meet exactly once. If \(a_i\) counts free columns through \(G\) row \(i\), then
\[
 \sum a_i=36,\quad \sum\binom{a_i}{2}=15,\quad
 \sum (a_i-1)(a_i-2)=0.
\]
Thus each \(a_i\) is one or two. The fifteen rows with two correspond bijectively to the edges of the complete graph on the six free columns.

Each of the remaining fifteen \(G\) columns meets both short columns, so contains exactly two \(B\) rows and four \(G\) rows. Each of the ten \(B\) columns also meets both short columns and contains one \(S\) row, hence has three \(G\) rows. Each \(G\) row lies on zero or two \(B\) columns. Indeed the transposed free-column argument says it misses both short rows or meets both, once each. Let this number of \(B\) columns be \(b_i\). Counting the other \(20\) clean rows met by row \(i\) gives
\[
 20=5a_i+2b_i+3(6-a_i-b_i),
 \qquad b_i=2a_i-2.
\]
Therefore the three \(G\) rows on each \(B\) column correspond to three disjoint edges of the complete graph, since meeting in a free column and in a \(B\) column is forbidden. They form a perfect matching.

The five columns through either short row give five such matchings covering all fifteen edges exactly once. The two resulting decompositions have no matching in common, as two columns cannot share three rows. This is impossible. On six labelled vertices there are fifteen perfect matchings and six decompositions, any two of which share exactly one matching. Here is a direct verification. Each perfect matching is edge-disjoint from eight others by inclusion-exclusion. Two edge-disjoint matchings form a six-cycle. Its complement consists of two triangles joined by three independent edges. A perfect matching of this complement uses either all three joining edges or exactly one. The first option strands two odd cycles, while each choice of one joining edge forces the rest of that matching. The resulting three matchings partition the complement. Thus every disjoint pair extends uniquely. Each matching belongs to \(8/4=2\) decompositions, giving \(15\cdot2/5=6\) decompositions. The five matchings of any decomposition lead to five distinct others, proving the assertion.

\section{One high vertex on each side}

Let \(H,K\) be the unique high row and column. They are tight, nonincident, and adjacent to all low vertices of the opposite kind. The seven columns on \(H\) and seven rows on \(K\) are matched bijectively by entries, because every such row meets \(H\) once and every such column meets \(K\) once. Name these columns and rows \(C_i,R_i\) according to the matching.

After removing these outer vertices and \(H,K\), the inner \(25\times25\) matrix has degree five throughout. Its rows are partitioned by the \(C_i\) into groups \(P_i\) of sizes \(a_i=d(C_i)-2\). Its columns are partitioned by the \(R_i\) into groups \(Q_i\) of sizes \(b_i=d(R_i)-2\). Each inner row hits at most one inner column from each group and none from its own indexed group, because \(R_i,C_i\) are incident. The transpose holds too. On either side the possible size lists are
\[
 (4,4,4,4,3,3,3),\qquad (4,4,4,4,4,3,2),\qquad (4,4,4,4,4,4,1).
\]

Within the inner matrix each row misses exactly four other rows since it meets \(5\cdot4=20\). A group of size \(a\) uses \(a-1\) of these misses internally, leaving \(5-a\) per row outside. Members of groups of size four are clean in the original matrix. Two such rows from different groups must meet by Section 4, necessarily in the inner matrix. So all their external misses must go to smaller groups.

For the second list, the twenty rows from groups of four demand twenty external misses, whereas the smaller groups can supply at most \(3\cdot2+2\cdot3=12\). The last list requires \(24\) and supplies at most four. Thus only the first list can occur, on either side.

\subsection{The graph of missed pairs}
We now use only the row groups. Write \(N\) for the inner matrix and draw an edge for every pair of rows that miss each other within \(N\). This graph is \(4\)-regular. Each group induces a clique. The sixteen rows in groups of four each have one edge leaving their group, always to a row in a group of three. The nine rows in groups of three have a total of \(18\) external edge ends. Exactly two ends remain after the sixteen edges have been accounted for. Thus there is \textbf{exactly one} edge joining different groups of three.

Label the groups of four by \(0,1,2,3\). Number the nine remaining rows from \(0\) through \(8\) in three consecutive triples, arranging the unique edge between triples to have ends \(0,3\). For each of the nine rows record the multiset of labels of its neighbors in the groups of four. The two endpoints have singleton lists and the others have lists of length two. Repetition within a list is allowed. Each label occurs four times, and every occurrence can be assigned a distinct row of its group, since each such row has just one external edge. The order of assignment only permutes rows within that group. Relabel so the first singleton is \(0\) and the other is \(0\) or \(1\). Sort the lists lexicographically within each triple apart from the designated endpoints. Every possible graph is represented, possibly more than once.

\subsection{Testing a prospective column}
Let \(D\) be the adjacency matrix of this graph of missed pairs, and \(J\) the all-ones matrix. Then
\[
 G=NN^{\mathsf T}=4I+J-D.
\]
The diagonal is five and the off-diagonal counts are zero or one. Thus \(\det G=(\det N)^2\). If \(G\) is invertible, every column \(v\) of \(N\) satisfies
\[
 v^{\mathsf T}G^{-1}v=1
\]
because \(N^{\mathsf T}G^{-1}N=I\). Its support must be five rows with no missed pair.

The checker in \code{inner.py} generates \(12{,}255\) patterns. It computes the full determinants by fraction-free elimination, checking positive pivots throughout. Only \(24\) patterns have square determinant. For each, it constructs the integer matrix \(A=(\det G)G^{-1}\) by rational elimination, verifies \(GA=(\det G)I\), and tests all \(\binom{25}{5}\) possible supports. In every case \textbf{no} support avoiding missed pairs satisfies \(v^{\mathsf T}Av=\det G\). Thus even a single column is impossible. This rules out the second family.

\section{More than one high vertex}

\subsection{Four or five high vertices, with low degrees all five}

Here both profiles are \((5^{h+2},7^h)\), where \(h=4\) or \(5\). Each high row uses at least three low columns. If one used four or more, all others would need at least two from the remaining \(h-2\) low columns. Their pairs must be distinct, impossible since \(\binom{h-2}2<h-1\). Thus all high rows and columns are tight and use exactly three lows.

Choose two high rows meeting in a low column. The other six columns of each row have degrees \(5,5,6,6,6,6\). The three special rows on the common column, besides the two chosen rows, are the only other rows outside the grid. This gives \(28\) cells, type \(A\) in M3. There are \(20\) outside columns. Each contains at most one special row, so its grid matching has size four, five or six. High columns must contain a special row.

For \(h=4\), the six low columns each have exactly two high neighbors. Indeed the twelve incidences give a minimum of six pairs of high rows sharing low columns, and there are only six pairs available. All pairs are thus used. The transpose also holds. A low row uses two high columns and has three other slots. It must reach all four high rows. It cannot do this through high columns, and each ordinary column is incident with at most one high row. Therefore it has a low neighbor. Choose as common column a low column incident with at least one low row. It has no further high neighbor.

Let \(l\ge1\) be the number of low special rows and \(e\) the number of size-four matchings. Only one outside low column exists, so \(e\le1\). Counting the total matching sizes by the \(28\) cell rows gives
\[
 100+F-e=108+l.
\]
Hence \(F=9\) or \(10\) by M3, and at least \(29-2F\) matchings are of size five. At most two cell rows can have load five. This contradicts M3.

For \(h=5\), fifteen high-row incidences with seven low columns force some low column to have at least three high neighbors. Choose it as common column. Its other high neighbors each need both remaining outside low columns, since sharing a second column with either chosen row is impossible. Thus exactly one special row is high. Both outside low columns contain it, giving two disjoint size-four matchings. If \(l\) special rows are low, then
\[
 100+F-2=107+l,\qquad F=9+l.
\]
Thus \(F=9\) or \(10\). First leave out the two size-four matchings. At most two cell rows can have load five. The checker enumerates the \(F\) full and \(18-F\) size-five matchings. Across the seven hole arrangements there are \(2432\) collections for \(F=9\) and \(32\) for \(F=10\), all on one board. In the representative used by the checker the holes are
\[
 (1,5),(2,5),(3,6),(4,6),(5,1),(5,2),(6,3),(6,4)
\]
with indices starting at one. No cell yet has load five. A load below three cannot be repaired because the two remaining matchings are disjoint.

Both high cell rows must now have load four and belong to one remaining matching each. Each needs three low columns, so both of its axes must be low and its remaining entry must be on an outside low column. This requires an axis group of size four in each direction. Testing these conditions leaves \(64\) collections for \(F=9\) and none for \(F=10\). For each surviving collection, enumerate every four-cell matching meeting the preceding matchings in at most one cell. It must raise exactly one cell to load five. That cell must then meet every other cell row via a grid axis or a selected matching, since it is tight and cannot be on the final matching. No choice works.

\subsection[Three high vertices]{Three high vertices, profile \((4^2,5,7^3)\)}

Every high row must use two of the three low columns. Their pairs must all be different, so each uses exactly two. The two using the degree-five column are tight. Use them as axes. The hole counts are type \(B\) of M3. The third high row is a cell row and all low columns occur within the union of the axes and their common column. Each outside column therefore has matching size five or six. The total matching size is at least \(108\) since the three special rows are not high. Thus \(8\le F\le10\) by M3. Only one load of five is possible. M3 excludes this case.

\subsection[Five high vertices]{Five high vertices, profile \((4^2,5^3,7^5)\)}

After the tight-pair test there are six possible low-neighbor assignments up to ordering the high vertices. The replay checks the following facts in all six. Exactly two high vertices are tight. Each degree-four column touches three high rows, and the two degree-four columns share a high row. Both tight high columns must meet both degree-four columns. Neither tight high column can use a high row. Hence they must both use the single nonhigh row available on each degree-four column. These two available rows are distinct, since the degree-four columns already share a high row. This is a forbidden rectangle.

\subsection[Six high vertices]{Six high vertices, profile \((4^4,7^6)\)}

The six high rows use all six pairs of low columns, one each, and the transpose holds. Each high vertex has one slack unit. Let \(m\) be the number of high-to-high incidences. There must be at least \(24-(6-m)\) meetings of high rows with low rows. Each low row has three high columns, and high columns in total supply \(3m\) meetings. Its remaining column supplies at most three more meetings if low and at most two if ordinary, since the corresponding low pairs must then be disjoint. Thus
\[
 18+m\le3m+12.
\]
Consequently \(m=6\). High vertices form a matching across the sides and miss no vertex on their own side. Every low row uses a low column for its last entry. The transpose holds.

Each high row uses four ordinary columns. The three complementary pairs of high rows with disjoint low neighborhoods must meet through ordinary columns. Hence of the \(23\) ordinary columns, three touch two high rows, eighteen touch one, and two touch none. Every ordinary row meets all six high rows through its six columns, none low. Each high column touches one high row. Thus each ordinary row uses equally many double and zero ordinary columns. The two zero columns have twelve entries, all in ordinary rows. A row using \(a\) of each extreme kind accounts for \(a^2\ge a\) intersections, forcing at least twelve intersections between the two groups of columns. There are only \(3\cdot2=6\) pairs. This contradiction finishes the last case.

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
Proposition~\ref{profiles} restricts the profiles to three families. Sections~4 and~5 exclude the first two, and the preceding arguments exclude every member of the third. Thus weight \(196\) is impossible. The witness in Appendix~A attains \(195\).
\end{proof}

\clearpage
\section*{Scope of the computation}
The search in Section~3 acts on a small part of the incidence matrix. It decides which pairs of profiles survive a relaxation. It does not decide which of those profiles extend to a matrix. For example, the last profile survives the relaxation because the slack of the high vertices permits enough meetings in aggregate. The distribution of double and zero columns then forces more intersections than there are pairs of columns. This last count illustrates why it is useful to retain the surviving configurations.

The ordering rule of GCTS can affect the work done before a successful branch. We make no claim of a speed advantage. In fact, the alternative calculation in Appendix~B reaches the same list by propagating constraints. The permutation searches and the Gram matrix calculation are separate finite arguments. The latter uses a general necessary condition for an invertible square incidence matrix. Whether the same test substantially reduces the cases at neighboring orders remains open in this investigation.

\appendix
\section[The construction]{A matrix with \(195\) ones}
The following are the row supports of the construction credited to \code{daniel-munro} in~\cite{witness}. Both indices start at one. For every row, mark every unordered pair from its support. No pair is marked twice, which verifies the rectangle condition. The support sizes sum to \(195\). The file \code{seed.csv} gives the same matrix in binary.
\begin{center}
\setlength{\tabcolsep}{4pt}
\small
\begin{tabular}{@{}rl@{\qquad}rl@{\qquad}rl@{}}
\toprule
\(i\)&Support&\(i\)&Support&\(i\)&Support\\
\midrule
\(1\)&\(2,3,15,24,25,31\)&\(12\)&\(5,8,13,25,29,33\)&\(23\)&\(6,10,18,20,30,31\)\\
\(2\)&\(2,4,11,13,26,30\)&\(13\)&\(10,17,19,26,29,32\)&\(24\)&\(7,12,13,27,31,32\)\\
\(3\)&\(5,6,11,14,15,19\)&\(14\)&\(1,8,14,26,28,31\)&\(25\)&\(1,2,5,17,20,21\)\\
\(4\)&\(1,7,19,22,24,30\)&\(15\)&\(6,7,9,21,25,26\)&\(26\)&\(1,9,10,13,15,16\)\\
\(5\)&\(3,9,11,17,27,33\)&\(16\)&\(2,6,8,16,22,32\)&\(27\)&\(4,7,8,15,17,18\)\\
\(6\)&\(5,9,22,23,31\)&\(17\)&\(3,8,19,20,23\)&\(28\)&\(8,10,11,12,21,24\)\\
\(7\)&\(5,16,18,24,26,27\)&\(18\)&\(2,7,10,14,23,33\)&\(29\)&\(12,14,16,17,25,30\)\\
\(8\)&\(7,11,16,20,28,29\)&\(19\)&\(12,15,20,22,26,33\)&\(30\)&\(2,9,12,18,19,28\)\\
\(9\)&\(1,3,4,6,12,29\)&\(20\)&\(3,5,28,30,32\)&\(31\)&\(4,9,14,20,24,32\)\\
\(10\)&\(4,10,22,25,27,28\)&\(21\)&\(6,13,17,23,24,28\)&\(32\)&\(1,11,18,23,25,32\)\\
\(11\)&\(3,13,14,18,21,22\)&\(22\)&\(15,21,23,27,29,30\)&\(33\)&\(4,16,19,21,31,33\)\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\section{Reproduction and cross-checks}
The source archive includes the verification programs in \code{anc/}. From the extraction root run the following with Python 3.10 or later, the standard library and assertions enabled.
\begin{verbatim}
python3 anc/certify.py
\end{verbatim}
The profile code writes intermediate files in a temporary directory. The grid checks can take several minutes. Any failed assertion terminates the run.
The driver checks the witness, the inner matrix tests, the grid assertions, the \(K_6\) factorization count, the final profile list and the six assignments in Section~6.3. The graph bound of Section~1 and the deductions in the text are outside the driver. The programs perform exhaustive computations, without a formal proof of their implementation.

\paragraph{Alternative degree test.}
The second implementation enumerates degree multiplicities from largest to smallest. For every prefix of \(h\) high vertices with \(t\) edges, write \(t-2=33j+r\), \(0\le r<33\). Then \(\sum_i(x_i+y_i)^2\ge33j^2+r(2j+1)\). Also
\[
 \sum_i\left(x_i y_i+\binom{x_i}{2}\right)\le32h-5t+\binom h2.
\]
At fixed total \(t\) the left side has minimum equal to the sum of the \(t\) cheapest increments \(y_i+k\), \(0\le k<\min(h,d_i)\), where \(d_i\) denotes the degree of column \(i\). Each list increases, so the selected increments may be taken in prefix order. This gives \(276\) candidate pairs under these different preliminary filters. After enumerating the high-to-low incidences, the program iteratively removes low-neighborhood choices having no compatible choice at another point or exceeding a budget even with minimum remaining costs. This leaves precisely the thirteen pairs of Section~3 without branching on low-to-low entries.

\paragraph{Grid coverage.}
For each pair of margins the second check expands all representatives by permutations preserving the margins. It tests that the orbits are disjoint and compares their total size with a recurrence that chooses every possible first row of holes and decrements the corresponding column counts. A labeled board here has fixed ordered margins.
\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Margins & Labeled boards & Representatives & Tests\\
\midrule
M1, uniform & \(720\)&\(1\)&\(1\)\\
M1, mixed & \(360\)&\(1\)&\(1\)\\
M2 & \(1200\)&\(2\)&\(12\)\\
M3, type \(A\) & \(2172\)&\(7\)&\(35\)\\
M3, type \(B\) & \(800\)&\(2\)&\(8\)\\
\bottomrule
\end{tabular}
\end{center}
We compared the Python replay with the original C++ enumeration, which constructs matchings one row at a time, and a second C++ implementation using greedy coloring to bound clique size. The counts agreed for all \(57\) tests. As an additional check in Section~6.1, a high cell on two short axes sees six other cells on its axes and eighteen more through its four existing matchings. The three remaining cells are forced partners. The separate check found no disjoint pair of such completions. The supplied Python test instead excludes even the first matching as described in Section~6.1.

\clearpage
\section*{Computational record}
The table identifies the files in \code{anc/}. The supplied GCTS program reproduces the original JavaScript point selector for this problem, including its seeded shuffle. Here each choice covers a single point, and every point starts at step zero. The original JavaScript and C++ implementations were used for comparison. Only the Python replay and the witness are needed to check the finite parts of the proof.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Part of the proof & Source files\\
\midrule
Degree and support enumeration & \code{d196.py}, \code{reduce.py}\\
Joint search & \code{mutual.py}\\
Grid orbits and matchings & \code{holes.py}, \code{grids.py}\\
Gram test & \code{inner.py}\\
Driver and witness & \code{certify.py}, \code{seed.csv}\\
Alternative profiles & \code{auditprofiles.py}, \code{auditlow.py}\\
\bottomrule
\end{tabular}
\end{center}
\paragraph{Contributions and status.}
Yao Liu initiated the GCTS investigation and directed the choice of problem and research goals. OpenAI Codex developed the reductions and programs in this investigation, ran the computations and drafted the manuscript. The cross-checks share mathematical assumptions and were developed within the same investigation. The proof awaits independent review. We claim no priority for the lower construction or for the general matrix identities.

\end{document}